\documentclass[11pt,a4paper,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}\usepackage[expansion=false]{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,enumitem,multirow}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,fit,shapes.geometric}
\definecolor{internalred}{HTML}{A81824}
\definecolor{citeblue}{HTML}{003EA8}
\definecolor{linkgreen}{HTML}{00684A}
\usepackage[colorlinks=true,linkcolor=internalred,citecolor=citeblue,urlcolor=linkgreen,
            pdfusetitle,bookmarksdepth=2,bookmarksnumbered=true,pdflang={en}]{hyperref}
\usepackage[nameinlink,capitalize,noabbrev]{cleveref}
\setlist[enumerate]{leftmargin=7mm,itemsep=2pt,topsep=3pt}
\setlist[itemize]{leftmargin=6mm,itemsep=2pt,topsep=3pt}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]

\newtheorem{main}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}

\theoremstyle{definition}\newtheorem{example}[lemma]{Example}
\newcommand{\ZZ}{\mathbb Z}

\newcommand{\FF}{\mathbb F}

\tikzset{nd/.style={draw,rounded corners=2pt,align=center,inner sep=4pt,text width=35mm,minimum height=11mm,font=\footnotesize},mainnode/.style={nd,thick,fill=gray!10},ext/.style={nd,dashed,draw=citeblue},arr/.style={-{Stealth[length=4pt]}}}

\makeatletter
\def\@setauthors{\begingroup\normalfont\centering
  \begin{tabular}{@{}c@{\hspace{2.7em}}c@{}}
  \textsc{Santiago Pineda Montoya}&\textsc{Vedran Men{\dj}u\v{s}i\'c}\\[2pt]
  \small Colombia&\small Croatia
  \end{tabular}\par\nobreak\vspace{5pt}
  {\small\scshape Research manuscript\par}\endgroup}
\makeatother
\hypersetup{pdfauthor={Santiago Pineda Montoya and Vedran Menđušić},pdftitle={Two-term symmetrisation for binomial powers at a boundary of the digit range}}
\begin{document}
\title[Two-term symmetrisation of binomial powers]{Two-term symmetrisation for binomial powers at a boundary of the digit range}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\date{2 January 2027}
\begin{abstract}
We study binomial powers under digit interchanges. In the boundary case
all upper digits below the last are $p-1$ and the last digit is positive.
For an odd prime and exponent $e$, two complementary choices
attain the full precision $s+1+v_p(e)$ independently of the
length $s$. We determine the exact precision of every pair from
the highest position of agreement. We classify two-point unit
weights. For arbitrary weights we determine the first possible
failure of the one-position tests. At that precision exactly
one additional weighted sum on the three highest bits can be
required. This yields a complete criterion up to full precision
for all lengths at most six, with at most two extra tests.
For mixed upper words we give a sharp complementary-pair law
under explicit nonvanishing conditions. The precision is controlled
by the length of the initial run of maximal digits and the
valuation of the exponent. For arbitrary upper indices and lengths a finite-difference
transfer computes the minimum valuation at any prescribed
precision, including for weights presented by products of matrices.
\end{abstract}
\maketitle
\tableofcontents
\section{The boundary case for the upper digits}
Let $p$ be an odd prime and $e,s\ge1$ integers. Set
$\nu=v_p(e)$, $B=1+\nu$, $J=s+B$ and $v_p(0)=+\infty$.
Fix a digit $1\le c\le p-1$. The upper digit list, in increasing
order of significance, consists of $s+1$ copies of $p-1$ followed
by $c$. Write $N_h(t)=(t+1)p^h-1$. For a lower index $z\ge0$
put $D_h(t,z)=\binom{N_h(t)}z^e$, with value zero when
$z>N_h(t)$.

Choose end digits $a,b$ and $s$ ordered pairs of digits
$(d_i,f_i)$, all entries in $[0,p-1]$. For $x\in E=\FF_2^s$
swap pair $i$ if $x_i=1$ and write $k,k'$ for the two resulting
integers, the digit at $i$ having place value $p^{i-1}$.
Define
\begin{align*}
 A(x)={}&D_{s+1}(c,a+pk+p^{s+1}b)D_s(0,k')\\
        &-D_{s+1}(0,a+pk)D_s(c,k'+p^s b).
\end{align*}
For a weight $w:E\to\ZZ_p$ let $\beta(w)$ be the minimum of
$v_p(\sum_xw(x)A(x))$ over all lower digits, with $p,e,s,c$
fixed. Write $\delta_x$ for a point mass and $\bar x$ for the
bitwise complement. Equal digits still give indexed choices.

\subsection*{Relation to earlier work}
Varchenko and Zudilin \cite[Conjecture 7.1]{VZ} use the constant
upper digit $(p-1)/2$ and $e=2$. Our earlier paper
\cite[Theorem A and Corollary 3.2]{W} treats constant upper
digits. At a repeated digit in $[1,p-2]$ and $p\nmid e$,
full uniform precision requires all $2^s$ indexed choices
in a nonempty fixed subset. For the repeated digit $p-1$ the
same Theorem A already gives the sharp full-sum exponent.
For varying digits, \cite[Theorem 2.3]{W} gives the full-sum
bound $s+1$ by taking starts $0,1$, ends $s+2,s+1$ and
polynomials $\prod_{j=1}^{e}(1+X_j)^{u_i}$ at positions with
upper digit $u_i$. The theorem uses every interchange.

Here we determine the uniform loss from retaining just two
choices. Even at the common endpoint $c=p-1$, the earlier
subset bound excludes this digit from its hypotheses.
Theorems~\ref{pair} and~\ref{weights} classify pairs and their
unit weights. Theorems~\ref{three}--\ref{six} measure
when testing one position at a time suffices. We reuse the
character separation of \cite[Theorem 3.1]{W} and its module
method \cite[Theorem 5.5]{W}. Our transfer in
Theorem~\ref{transfer} uses two lower suffixes and allows four
unrelated upper indices, matrix weights and $p=2$.
The final Theorem~\ref{mixed} returns to odd primes and determines
the complementary precision for a family of mixed upper digits.
All arguments below are given independently of those earlier
results.

\begin{main}[Precision of every pair]\label{pair}
For $x,y\in E$ let
$i(x,y)=\max(\{0\}\cup\{1\le i\le s:x_i=y_i\})$. Then
\[
            \boxed{\beta(\delta_x+\delta_y)=J-i(x,y).}
\]
In particular each single choice has precision exactly $B$.
The full cube and each complementary pair have precision exactly
$J$. For $B<j\le J$ the minimum size of a nonempty subset of
precision at least $j$ is two. Its minimisers are exactly
the pairs differing at every position $i>J-j$.
\end{main}

\begin{main}[Weights]\label{weights}
For $B\le j\le J$, if $\beta(w)\ge j$, then for every $1\le i\le s$,
\[
 \sum_x(-1)^{x_i}w(x)\equiv0\pmod{p^{\max(0,j-J+i)}} .
\]
For $u,v\in\ZZ_p^\times$ and $B<j\le J$, the condition
$\beta(u\delta_x+v\delta_y)\ge j$ holds precisely in the
following two cases.
\begin{itemize}
\item All bits at $i>J-j$ differ and $u\equiv v\bmod p^{j-B}$.
\item All bits at $i>J-j$ agree and $u\equiv-v\bmod p^{j-B}$.
\end{itemize}
No weight of unit total has precision exceeding $J$.
\end{main}
The joint proof of Theorems~\ref{pair} and~\ref{weights}
is in Sections~\ref{remove25} and~\ref{prefix25}. To explain the
mixed case, let $u_0,\ldots,u_s,c$ be the upper digits and
$r$ the length of the initial run of $p-1$ among $u_0,\ldots,u_s$.
When $u_0,u_1,u_s$ are positive, Theorem~\ref{mixed}
gives the complementary precision
\[
                         \min(J,r+2+2\nu).
\]
Thus in this range a complementary pair has full precision
if and only if $r+1+\nu\ge s$.
\section{Proof strategy and dependencies}
Removing the lowest digit makes the two products alternating up
to the required precision. The second calculation measures the
effect of changing a prefix. A single nonzero digit gives
the reverse bound and tests each marginal separately. We then
separate all Walsh characters by translating the input pairs.
Harmonic sums for the last few factors determine the first
three-position condition in Theorem~\ref{firsttriple}.

\begin{center}
\begin{tikzpicture}[node distance=6mm and 8mm]
\node[nd] (u) {Unit expansion\\\eqref{exp}};
\node[mainnode,right=of u] (p) {Pair precision\\Theorem~\ref{pair}};
\node[mainnode,right=of p] (w) {Weights\\Theorem~\ref{weights}};
\node[nd,below=of w] (d) {Walsh tests\\Theorem~\ref{three}};
\node[mainnode,left=of d] (b) {First obstruction\\Theorem~\ref{firsttriple}};
\node[mainnode,left=of b] (t) {Six increments\\Theorem~\ref{six}};
\node[nd,below=of t] (f) {Digit stripping\\\eqref{strip}};
\node[mainnode,below=of b] (m) {Mixed digits\\Theorem~\ref{mixed}};
\node[mainnode,below=of d] (a) {Exact transfer\\Theorem~\ref{transfer}};
\foreach \x/\y in {u/p,p/w,w/d,d/b,b/t,f/m}\draw[arr](\x)--(\y);
\draw[arr] (f.south) -- ++(0,-4mm) -| (a.south);
\end{tikzpicture}
\end{center}
Heavy boxes show the main conclusions. The two results in the bottom row use the common digit-stripping identity. Only the transfer needs the higher finite differences. The arrows record the main tools.

\section{Removing one digit}\label{remove25}
For $h\ge1$ define the unit product
\[
 L_h(t,z)=\prod_{\substack{1\le m\le z\\p\nmid m}}
                     (1-(t+1)p^h/m).
\]
For $z$ a nonnegative integer one has
\[
 \binom{N_h(t)}z=(-1)^{z-\lfloor z/p\rfloor}
 L_h(t,z)\binom{N_{h-1}(t)}{\lfloor z/p\rfloor}.
\]
Indeed the signed binomial product has factors $1-(t+1)p^h/m$.
Separate the multiples of $p$. This includes the zero case.
Put $H_a=\sum_{i=1}^a 1/i$, with empty sum zero.
For $z\equiv a\bmod p$ and $e_0=e/p^\nu$ we have
\begin{equation}\label{exp}
 L_h(t,z)^e\equiv 1-e_0(t+1)p^{h+\nu}H_a\pmod{p^{h+\nu+1}}.
\end{equation}
For exponent one this is expansion of a product, since every
complete block of unit residues has zero reciprocal sum modulo
$p$. For general $e$ raise first to $e_0$, then use
$(1+p^l v)^p\equiv1+p^{l+1}v\bmod p^{l+2}$ for $l\ge1$,
by the binomial theorem and oddness of $p$.

Put $C(z)=D_s(c,z+p^s b)$, $D(z)=D_s(0,z)$.
Removing digit $a$ gives a common sign $(-1)^{ae}$,
since the residual exponent in either term has the form
$e(a+(p-1)z)$ for an integer $z$.
Modulo $p^J$ one obtains
\begin{equation}\label{alternating}
 A(x)\equiv(-1)^{ae}\big(C(k)D(k')-D(k)C(k')\big).
\end{equation}
Thus $A(x)+A(\bar x)$ vanishes to precision $J$.
More precisely \eqref{exp} gives
\[
 A(x)+A(\bar x)\equiv
 -(-1)^{ae}e_0 c p^J H_a\big(C(k)D(k')+D(k)C(k')\big)
 \pmod {p^{J+1}} .
\]
For $a=1$, $b=0$ and all internal lower digits zero, $A(x)$
is independent of $x$ and has valuation precisely $J$. This
proves sharpness for any complementary pair, for the full cube by
partitioning it into pairs, and the upper bound for unit total.
\section{Prefix dependence and the converse}\label{prefix25}
\begin{proof}[Proof of Theorems~\ref{pair} and~\ref{weights}]
Use the unit products and complementary cancellation established in Section~\ref{remove25}. Iterating the digit removal gives, for $0\le z<p^s$,
\[
 C(z)=(-1)^{ez}\binom cb^e
 \prod_{h=1}^s L_h(c,\lfloor z/p^{s-h}\rfloor+p^h b)^e .
\]
Indeed the sign exponent before multiplication by $e$ is
$z+(p^s-1)b$, with the same parity as $z$.
The same formula gives $D(z)$ with $c=b=0$.
In each product in \eqref{alternating} the sign depends on
$k+k'$ only, which is invariant under every swap.
If two choices differ only at positions at most $i$, all factors
with $h\le s-i$ agree. All remaining factors are one modulo
$p^{J-i}$ by \eqref{exp}. Consequently $A(y)$ and $A(\bar x)$
agree modulo $p^{J-i(x,y)}$. Together with complementary
cancellation this proves the lower bound in Theorem~\ref{pair}.

For $1\le i\le s$ take $a=b=0$, $(d_i,f_i)=(1,0)$ and
all other pairs zero. The two possible values of $A$ modulo
$p^J$ are opposite by \eqref{alternating}. The value for
$x_i=0$ equals
\[
 \binom{(c+1)p^{s+1}-1}{p^i}^{e}
       -\binom{p^{s+1}-1}{p^i}^{e}
\]
and has valuation exactly $J-i$. In the signed products the
unique denominator of valuation $i$ is $p^i$. The ratio of the
two products before powering is therefore
$1-cp^{s+1-i}$ modulo $p^{s+2-i}$. Both are units and powering
adds $\nu$ to the valuation of their difference.
If this value is $V$, the weighted test is
$V\sum_x(-1)^{x_i}w(x)$ modulo $p^J$. Since $v_p(V)=J-i$,
divisibility by $p^j$ is equivalent to the stated marginal
condition for this input. This proves necessity. If $x_i=y_i$ the two terms add with
the same sign, and two is a unit. Taking $i=i(x,y)>0$ gives
the reverse bound in Theorem~\ref{pair}. The case $i=0$ was
already settled. Taking $y=x$ proves the single-choice assertion.

For unit weights and $j>B$, the marginal at $s$ forces
$u\equiv v\bmod p^{j-B}$ for different top bits and
$u\equiv-v\bmod p^{j-B}$ for equal ones. Every other marginal
at $i>J-j$ must force the same sign modulo $p$ since $2u$ is a
unit. Conversely in the first case the pair sum vanishes to
precision $j$ by Theorem~\ref{pair}. In the second case the
difference does so by prefix dependence with $i=J-j$.
The error from replacing $v$ by $\pm u$ is divisible by $p^j$
since every single choice has precision at least $B$.
For a weight of unit total the constant input $a=1$, $b=0$ with all interior digits zero has valuation $J$, since multiplication by the total does not change it. Finally every singleton has precision $B$ and complementary pairs attain $J$. Thus for $B<j\le J$ the minimum is two, and the exact formula for $i(x,y)$ gives all minimizers.
\end{proof}

\section{Arbitrary supports through three precision increments}
For $w:E\to\ZZ_p$ put $m_i(w)=\sum_x(-1)^{x_i}w(x)$.
\begin{main}\label{three}
When $B\le j\le\min(J,B+3)$ the marginal conditions of
Theorem~\ref{weights} are also sufficient for every $w$.
In particular for $s\le3$ and unit total one has
\[
 \beta(w)=\min\big(\{J\}\cup
   \{J-i+v_p(m_i(w)):1\le i\le s\}\big).
\]
\end{main}
\begin{proof}
Expand $A$ in the characters
$\chi_S(x)=(-1)^{\sum_{i\in S}x_i}$ for $S\subseteq\{1,\dots,s\}$.
Its coefficient is $a_S=2^{-s}\sum_x\chi_S(x)A(x)$, by
orthogonality and invertibility of two. Even cardinalities give
$a_S\equiv0\bmod p^J$ by complementary cancellation.
If $i=\min S$ for a nonempty $S$, grouping by flips of bit $i$
and using prefix dependence gives $v_p(a_S)\ge J-i$.

We claim $v_p(a_S)\ge J-i+1$ when $|S|\ge2$. Indeed in the
factorisation of $C(k)D(k')$ the factors depending on bit $i$
start at $h=s-i+1$. Higher $h$ give one modulo $p^{J-i+1}$.
At this first $h$ the linear terms in \eqref{exp} depend only on
the digits at $i$. All factors of smaller $h$ are independent
of bit $i$ and equal to one modulo $p$. Hence the change on
flipping bit $i$, reduced modulo $p^{J-i+1}$, depends only on
$x_i$. The total sign and $\binom cb^e$ do not change. This
applies also to $D(k)C(k')$, and \eqref{alternating} suffices
because $J-i+1\le J$. Summing with respect to any second bit
of $S$ proves the claim.

For $|S|$ odd and at least three one has $i\le s-2$,
so $J-i+1\ge B+3$. Only singletons remain below the stated
precision. Their contribution is $\sum_i a_{\{i\}}m_i(w)$,
which vanishes modulo $p^j$ under the marginal conditions.
The formula follows by necessity and the unit-total ceiling.
\end{proof}

There is a further test for complementary symmetry. If
$w(x)=w(\bar x)$ then $\beta(w)\ge J+1$ exactly when
$p\mid\sum_xw(x)$. Indeed the formula for the complementary
sum modulo $p^{J+1}$ divided by $p^J$ is independent of the
choice modulo $p$, since $C(k)D(k')\equiv
(-1)^{e(k+k')}\binom cb^e\bmod p$. Sum over pairs for
sufficiency and use the unit-total ceiling for necessity.

\section{The first three-bit obstruction}
For a set of positions $S$ let $m_S(w)=\sum_x\chi_S(x)w(x)$,
so that $m_{\{i\}}(w)=m_i(w)$. Put
\[
 R=\begin{cases}
 B+4&\nu=0,\\
 B+5&\nu>0.
 \end{cases}
\]
When $s\ge3$ let $I=\{s-2,s-1,s\}$. We first record the translation
argument of \cite[proof of Theorem 3.1, Step 4]{W}, which
applies to the present upper digits as well. Given a fixed lower tuple
$\lambda$, write $a_S(\lambda)$ for the character coefficient
defined in the proof of Theorem~\ref{three}, and set
$\alpha_S=\min_\lambda v_p(a_S(\lambda))$.

\begin{proposition}\label{separate}
For every weight,
\[
 \beta(w)=\min_{S\subseteq\{1,\ldots,s\}}
                 \left(\alpha_S+v_p(m_S(w))\right).
\]
\end{proposition}
\begin{proof}
For fixed $\lambda$ and any $y\in E$ there is a lower tuple
whose function is $A(x+y)$, obtained by interchanging the input
pairs according to $y$. Thus every value of
\[
 y\longmapsto\sum_xw(x)A(x+y)
      =\sum_S a_S(\lambda)m_S(w)\chi_S(y)
\]
is divisible by $p^{\beta(w)}$ if the minimum is finite.
The same divisibility holds for each coefficient, by Fourier
inversion over $\ZZ_p$. The converse follows by evaluation at
$y=0$, and identical vanishing is equivalent on both sides.
Taking the minimum over $\lambda$ gives the formula.
\end{proof}

\begin{main}[Marginals and the first obstruction]\label{firsttriple}
For $B\le j\le\min(J,R+1)$ the condition $\beta(w)\ge j$ is
equivalent to the marginal conditions of Theorem~\ref{weights}
together with the following single additional test, when applicable.
If $j=R+1$ and either $\nu>0$ or $c\ne p-2$, require
\[
                         m_I(w)\equiv0\pmod p .
\]
In particular the marginal conditions alone suffice through
$\min(J,B+4)$ for every exponent, and through $\min(J,B+5)$
when $p\mid e$ or $c=p-2$. For $s\le5$, and also for $s=6$
when $p\mid e$, these tests determine $\beta(w)$ exactly for every
weight of unit total.
\end{main}

\begin{proof}
Theorem~\ref{three} handles $s\le3$, so suppose $s\ge4$.
Let $g_i(x)$ be the digit of $k$ at $i$ and $g'_i(x)$ the
corresponding digit of $k'$. Put $z_h=\lfloor k/p^{s-h}\rfloor$
and $z'_h=\lfloor k'/p^{s-h}\rfloor$. Define
\begin{align*}
 T_h(x)&=L_h(c,z_h+p^h b)^e L_h(0,z'_h)^e,\qquad U_h=T_h-1,\\
 P(x)&=\prod_{h=1}^s T_h(x),\qquad
 K=(-1)^{e(a+k+k')}\binom cb^e .
\end{align*}
The factor $K$ is constant in $x$. By \eqref{alternating},
$A(x)\equiv K(P(x)-P(\bar x))\bmod p^J$.
We compute the odd Fourier coefficients of order at least three
modulo $p^M$, where $M=\min(J,R+1)$.

\smallskip\noindent\emph{Harmonic sums and single factors.}
Write
\[
 \mathcal H(z)=\sum_{\substack{1\le m\le z\\ p\nmid m}}\frac1m,
 \qquad H_d^{(r)}=\sum_{m=1}^{d}m^{-r}\quad(0\le d<p).
\]
Modulo $p^r$, the sum $\mathcal H(z)$ depends only on $z\bmod p^r$.
Indeed any $p^r$ consecutive integers contain each unit residue
exactly once after removing multiples of $p$, and the reciprocals
cancel in opposite pairs. More precisely, for $0\le d<p$,
$y\ge0$ and $r\ge1$,
\begin{equation}\label{partialblock}
 \mathcal H(d+py)\equiv\mathcal H(py)
       +\sum_{l=0}^{r-1}(-py)^l H_d^{(l+1)}\pmod {p^r}.
\end{equation}
This follows by expanding the last $d$ reciprocals. Modulo $p^3$
each summand involves at most two digits. Indeed, writing
$y=u+pv$ modulo $p^2$ with $u,v$ digits, the term $\mathcal H(py)$
uses only $u,v$, the linear term splits into two terms, and the
quadratic term uses just $d,u$.
Modulo $p^4$, for an argument $d+pu+p^2v+p^3 b$, the only term
involving all three variable digits $d,u,v$ is
$2p^3uvH_d^{(3)}$, from the square in \eqref{partialblock}.
Modulo $p^2$ the only term involving both $d,u$ is
$-puH_d^{(2)}$.

For $h\ge3$ we have
\begin{equation}\label{linearhigh}
 U_h\equiv-e_0p^{\nu+h}\big((c+1)\mathcal H(z_h+p^h b)
                             +\mathcal H(z'_h)\big)
                  \pmod {p^{\nu+2h}}.
\end{equation}
Indeed the product before raising to $e$ has this linear term
with $e_0=1,\nu=0$ and all higher terms are multiples of $p^{2h}$.
For $l\ge2$ one has $v_p\binom el\ge\nu-v_p(l)$ and
$lh-v_p(l)\ge 2h$ for odd $p$ and $h\ge3$.
For $h=3$ and $\nu>0$ we need one further digit.
Write the unpowered product as $1+p^3F+p^6G$ with $F$ the
negative harmonic combination in \eqref{linearhigh}. Modulo
$p^{\nu+7}$ the additional terms after powering are
$ep^6G+\binom e2p^6F^2$, since $3l-v_p(l)\ge7$ for $l\ge3$.
Here $G\bmod p$ depends on at most the lowest two digits of
each argument. To see this, the complete blocks in each product
of factors $1-(t+1)X/m$ give identical polynomials modulo $p$
with constant coefficient one. Through degree two the product
of $n$ such blocks depends only on $n\bmod p$, by the binomial
theorem and invertibility of two. The remaining partial block
uses only the lowest digit. This proves the assertion for the
quadratic coefficient, including $p=3$. Also $F\bmod p$ uses
just the lowest digit. Neither correction contributes a triple.

\smallskip\noindent\emph{Products.}
Each $U_h$ is divisible by $p^{B+h-1}$, and after division
the first digit uses only position $s-h+1$ by \eqref{exp}.
The factors $U_1,U_2$ together use at most two positions.
All single $U_h$ with $h\ge4$ require at most three digits
of harmonic precision by \eqref{linearhigh}, so they are sums
of functions of at most two bits modulo $p^M$.
For $U_3$ we need at most three digits if $\nu=0$, and at most
four otherwise. In the latter case a triple can occur only at
order $p^{B+5}$, from the term $2p^3uvH_d^{(3)}$ above.

A product of at least three distinct $U_h$ has valuation at
least $3B+3>R$. Among pairs involving $h\ge3$, the only pair
possibly requiring more than the leading digit is $U_1U_3$,
since every other pair starts at $2B+3\ge R$. Leading products
involve at most two bits. For $U_1U_3$ we have $2B+2\ge R-1$,
with equality precisely when $B=1,2$. In these cases $U_1$
uses only the last bit, so a triple requires the two-bit term
in the second digit of $U_3$. Thus the only possible higher odd
support through order $R$ is $I$, and its coefficient has
valuation at least $R$ modulo $p^M$.

\smallskip\noindent\emph{Exact coefficient and its detection.}
It remains to treat $J\ge R+1$. Set
$\Delta_i=d_i-f_i$ and
$\Delta_i^{(r)}=H_{d_i}^{(r)}-H_{f_i}^{(r)}$. For the bit $i$,
a function of $g_i$ has nonconstant coefficient half its
difference at $d_i,f_i$. Using $g'_i$ reverses this sign.
Consequently the singleton coefficient of $U_1/p^B$ modulo $p$
is $-e_0 c\Delta_s^{(1)}/2$. The coefficient of
$\{s-2,s-1\}$ in $U_3$, divided by $p^{B+3}$ and reduced
modulo $p$, is
$e_0(c+2)\Delta_{s-2}^{(2)}\Delta_{s-1}/4$ by
\eqref{partialblock}. The direct triple in $U_3$ at $B+5$
when $\nu>0$ contributes
$-2e_0c\Delta_{s-2}^{(3)}\Delta_{s-1}\Delta_s/8$
after division. Combining the two sources and doubling for
$P(x)-P(\bar x)$ yields
\begin{align}
 \frac{a_I}{p^R}
 &\equiv-\frac{K e_0 c\,\Delta_{s-1}}4
   \left(
   \mathbf 1_{\nu\le1}e_0(c+2)
       \Delta_{s-2}^{(2)}\Delta_s^{(1)}
   +\mathbf 1_{\nu\ge1}2\Delta_{s-2}^{(3)}\Delta_s
   \right)\pmod p .\label{triplecoef}
\end{align}
Take $a=b=0$ and the pairs $(1,0)$ at $s-2,s-1$, leaving
all other pairs zero except at $s$. For $\nu=0$ take $(1,0)$
there too. This gives a unit exactly when $c\ne p-2$.
For $\nu>0$ take $(p-1,0)$ at $s$. Then
$H_{p-1}\equiv0\bmod p$, so the second term alone survives and
is a unit. If $\nu=0$ and $c=p-2$, the coefficient in
\eqref{triplecoef} vanishes for every tuple.
These choices determine the required truncated minimum for $I$.
All even supports disappear through precision $J$, and the
singleton minima are exactly $J-i$ by the single-position test.
Proposition~\ref{separate} proves the equivalence. The final
assertion follows from the unit-total ceiling in
Theorem~\ref{weights}.
\end{proof}

\begin{example}[First failure of the singleton tests]\label{counter}
Take $p=3$, $e=1$, $s=5$, $c=2$ and
$w=(1+\chi_I)/2$. This is a subset of $16$ choices with every
signed marginal zero and $m_I=16$. Theorem~\ref{firsttriple}
gives $\beta(w)=5$, whereas $J=6$. For a direct check, let
$a=b=0$, take pairs $(1,0)$ at the three highest positions
and $(0,0)$ elsewhere. In increasing order of
$k/9$ the eight values of $A$ modulo $729$ are
\[
 489,\ 273,\ 579,\ 606,\ 123,\ 150,\ 456,\ 240 .
\]
The weighted sum is $4(273+579+123+240)\equiv486\bmod729$.
This failure occurs at the smallest possible length and the
first precision at which the marginal tests can fail.
\end{example}

\section{Complete tests through six increments}
With $I$ as above and $s\ge6$, write $I'=\{s-3,s-2,s\}$.
\begin{main}\label{six}
Suppose $s\ge6$. At $j=B+6$ the marginal conditions of
Theorem~\ref{weights} are necessary and sufficient together
with the corresponding row of the following table.
\[
\begin{array}{c|cc}
  \text{parameters} &m_I(w)&m_{I'}(w)\\ \hline
  \nu=0,\ c\ne p-2 & 0\bmod p^2 &0\bmod p\\
  \nu=0,\ c=p-2 &0\bmod p &\text{unrestricted}\\
  \nu>0 &0\bmod p &\text{unrestricted}
\end{array}
\]
Hence for every $s\le6$ these tests and
Theorem~\ref{firsttriple} determine $\min(\beta(w),J)$, with
no truncation needed for weights of unit total.
\end{main}
\begin{proof}
The last row is Theorem~\ref{firsttriple}. Suppose $\nu=0$,
so $B=1$ and $j=7$. We work modulo $p^7$, using $K,U_h$ and
the digit differences from that proof. In particular $e=e_0$.
For $h=3$ the same calculation with $F,G$ remains valid through
order six when $\nu=0$. Thus the only single factor contributing
a higher odd support is $U_3$, which can contribute just $I$.
A product of three distinct factors contributes only for
$U_1U_2U_3$, through the product of three leading digits.
A product of four has valuation at least ten.

For pairs of factors the only possibilities with $h+k<6$,
$h<k$, are $(1,2),(1,3),(1,4),(2,3)$. Equality $h+k=6$
gives just two leading digits, so cannot contribute. The first
pair uses only two bits. The second and fourth are supported on
the last three positions. Thus only $U_1U_4$ can give an
additional triple. Its first possible three-bit term multiplies
the first digit of $U_1$ by the two-bit term in the second
digit of $U_4$. By \eqref{partialblock} and
\eqref{linearhigh}, the result has support $I'$ and
\begin{equation}\label{skip}
 \frac{a_{I'}}{p^6}\equiv
 -\frac{K e^2 c(c+2)}4
 \Delta_{s-3}^{(2)}\Delta_{s-2}\Delta_s^{(1)}
 \pmod p .
\end{equation}
When $c\ne p-2$ this is a unit for $a=b=0$ and pairs $(1,0)$
at $I'$ with zeros elsewhere. In this case
$\alpha_I=5$ by \eqref{triplecoef} and $\alpha_{I'}=6$,
giving the first row by Proposition~\ref{separate}.

Suppose now $c=p-2$. Equation~\eqref{skip} vanishes, and
$\alpha_I\ge6$ by Theorem~\ref{firsttriple} and its proof.
We now compute the exact coefficient in this case:
\begin{align}
 \frac{a_I}{p^6}\equiv
 &-\frac{K e c}4\Big(
  2\Delta_{s-2}^{(3)}\Delta_{s-1}\Delta_s
      + e\Delta_{s-2}^{(2)}\Delta_{s-1}\Delta_s^{(1)}
      \notag\\
 &\hspace{34mm}
      + e^2 c^2\Delta_{s-2}^{(1)}\Delta_{s-1}^{(1)}
             \Delta_s^{(1)}\Big)\pmod p .
 \label{exceptional}
\end{align}
The first term is the direct triple from $U_3$ as in the proof
of Theorem~\ref{firsttriple}. The third term comes from
the product of the three leading singleton coefficients in
$U_1U_2U_3$, each of which after normalisation equals
$-ec\Delta_i^{(1)}/2$ modulo $p$ for its respective bit $i$.

For the middle term we need the coefficient of $\{s-2,s-1\}$
in $U_3$ modulo $p^6$, since an existing triple in $U_3$
times $U_1$ would have valuation at least seven. In
\eqref{partialblock} modulo $p^3$ the only terms for this pair
are $-puH_d^{(2)}$ and $p^2u^2H_d^{(3)}$. Their two-bit
coefficients are unchanged under complementing both digits, so
they enter the harmonic combination with multiplier $c+2=p$.
The quadratic term therefore drops out, and the linear term
gives coefficient $ep^5\Delta_{s-2}^{(2)}\Delta_{s-1}/4$
modulo $p^6$ after \eqref{linearhigh}. Multiplication by
the first singleton of $U_1$ and by $2K$ gives the middle term.

Lastly, for $U_2U_3$, only one correction beyond the leading
digits is available. The first two digits of $U_3/p^3$ use
positions $s-2,s-1$ only. Multiplying by the leading digit of
$U_2/p^2$ cannot supply the missing position $s$. In the other
order the two-bit coefficient of $U_2/p^2$ vanishes modulo
$p^2$. Indeed \eqref{linearhigh} holds for $h=2$ modulo $p^4$
when $\nu=0$ by direct expansion, so this coefficient is
$p e(c+2)\Delta_{s-1}^{(2)}\Delta_s/4\bmod p^2$.
This completes \eqref{exceptional}. To attain the minimum,
take $a=b=0$, pairs $(1,0)$ at $s-2,s-1$, pair $(p-1,0)$ at
$s$ and zeros elsewhere. Then $\Delta_s^{(1)}\equiv0\bmod p$
and the direct triple survives alone as a unit after division.
Thus $\alpha_I=6$, proving the second row. The ceiling for unit total
finishes the proof.
\end{proof}

\section{An exact test at arbitrary length}\label{all}
Here we remove the precision cut-off in the algorithmic problem.
The short congruence tests above remain useful because they avoid
linear algebra. We allow arbitrary nonnegative integers $A_0,B_0,C_0,D_0$
in place of the four upper indices and write
\[
 \mathcal A(x)=
 \binom{A_0}{a+pk+p^{s+1}b}^{e}\binom{B_0}{k'}^{e}
 -
 \binom{C_0}{a+pk}^{e}\binom{D_0}{k'+p^sb}^{e}.
\]
Here $e\ge1$ and the lower digit notation is unchanged.
For this section even $p=2$ is allowed. Set $R_j=\ZZ/p^j\ZZ$,
where $j\ge1$. A matrix presentation of a weight modulo $p^j$
means a row $l$, a column $r$ and square matrices $M_i(0),M_i(1)$
of common size $h$ over $R_j$, with
\[
                w(x)=l\,M_1(x_1)\cdots M_s(x_s)\,r.
\]
We write $\beta_{\mathcal A}$ for the same minimum as $\beta$ using
$\mathcal A$ in place of $A$.

\begin{main}[Finite-difference transfer]\label{transfer}
For a weight in this presentation, $\min(j,\beta_{\mathcal A}(w))$
can be computed using $s$ successive module updates in ambient
dimension $2hj^2$ over $R_j$. Each update uses at most $p^2$
linear maps on a module given by at most $2hj^2$ generators.
For fixed $p,j,h,e$ the number of ring operations is linear
in $s$, given the upper digits and their required suffix residues.
For odd $p$, one such run with $h=1$ computes
$\min(j,\alpha_S)$ for any specified Fourier support $S$
in the original problem.
\end{main}

\subsection{Removing an arbitrary lower digit}
Define $U(0)=1$ on the integer line and extend in both directions
by $U(n)/U(n-1)=n$ if $p\nmid n$, and $1$ otherwise. All values
are $p$-adic units. For $N\ge0$ and $0\le d<p$ put
$H=\lfloor N/p\rfloor$, $\epsilon=\mathbf1_{d>N\bmod p}$ and
\[
 R_{N,d}(z)=\frac{U(N)}{U(d+pz)U(N-d-pz)},\qquad
 F_{N,d}(z)=\big(p^\epsilon(H-z)^\epsilon R_{N,d}(z)\big)^e,
\]
where exponent zero means one even at zero. For $z\ge0$,
\begin{equation}\label{strip}
 \binom N{d+pz}^{e}=F_{N,d}(z)\binom Hz^{e}.
\end{equation}
For an in-range lower index, separate the multiples of $p$
in the three factorials. The lower factorial quotients have
indices $z$ and $H-z-\epsilon$. This supplies exactly the displayed
extra factor in case of a borrow. Out of range, either $z>H$
or $z=H$ and $\epsilon=1$, so the right side vanishes too.

\begin{lemma}\label{smooth}
With $\Delta f(z)=f(z+1)-f(z)$ one has
$v_p(\Delta^n F_{N,d}(z))\ge n$ for every
$z,n\ge0$, with no dependence on the number of digits of $N$.
\end{lemma}
\begin{proof}
Put $R=R_{N,d}$ and $V(z)=R(z+1)/R(z)$. The numerator of $V$
is the product of the units in the interval
$(N-d-pz-p,N-d-pz]$, its denominator the analogous product in
$(d+pz,d+pz+p]$. Each contains each nonzero residue once.
Write $V(z)=A(pz)/B(pz)$ with factors $u-Y$ above
and $v+Y$ below. Modulo $p$, negation permutes the nonzero
residues and $(-1)^{p-1}=1$ in the residue field, even at two.
Hence $A(Y)-B(Y)$ vanishes coefficientwise modulo $p$.
As $B(0)$ is a unit, $(A-B)/B$ belongs to $p\ZZ_p[[Y]]$.
Substituting $Y=pz$ gives a convergent series for $V-1$
whose degree $i$ coefficient is divisible by $p^{i+1}$. Since
$\Delta^k$ kills powers of degree below $k$,
\[
            v_p(\Delta^k(V-1)(z))\ge k+1.
\]

Apply $\Delta^{n-1}$ to $\Delta R=R(V-1)$ for $n\ge1$.
By the finite-difference product rule each term is an integer
multiple of shifted differences of orders $n-1-k$ and $k$.
Induction gives valuation at least
$(n-1-k)+(k+1)=n$.
The same product rule preserves the bound under multiplication.
The extra affine factor $p(H-z)$ satisfies it as well. Taking
the $e$th power completes the proof.
\end{proof}

\subsection{States and their transitions}
Use two-variable functions on nonnegative arguments modulo $p^j$
with the preceding difference bound separately in each variable.
The grid of values on $\{0,\ldots,j-1\}^2$ determines each
such function. Indeed the Newton expansion on nonnegative integers
is finite at each input, and differences of order at least $j$
in either variable vanish modulo $p^j$. In one variable, the
coefficient of the sample at $a$ in evaluation at $z$ is
\[
 \sum_{i=a}^{j-1}(-1)^{i-a}\binom ia\binom zi.
\]
Apply this formula twice. All coefficients are integers. The
function class is closed under products and sums and under
$z\mapsto d+pz$: with $E$ denoting translation by one,
$(E^p-1)^n$ is divisible as an integral operator polynomial by
$(E-1)^n$. The bound at every translated starting point gives
the claim. In particular each of the following updates is a
well-defined linear operation on the reachable grids.

One may also retain only the triangular samples $(u,v)$ with
$u+v<j$. Indeed the initial functions below satisfy
$v_p(\Delta_u^a\Delta_v^bG)\ge a+b$ componentwise.
The two product rules, the two translation identities above
and the separated multipliers in the update preserve this bound.
All omitted Newton coefficients vanish and retained differences
use only triangular samples. This reduces the ambient dimension
to $hj(j+1)$. The implementation uses the square grid.

\begin{proof}[Proof of Theorem~\ref{transfer}]
A state consists of two grids of row vectors of length $h$.
For each possible $a$ start with the two functions
\[
        l F_{A_0,a}(u),\qquad l F_{C_0,a}(u)
\]
of $(u,v)$. The pairs of remaining upper indices are now
$(\lfloor A_0/p\rfloor,B_0)$ and $(\lfloor C_0/p\rfloor,D_0)$.
At position $i$ with input digits $(d,f)$ update each grid $G$
with current upper pair $(N,L)$ by the formula
\begin{align*}
 G'(u,v)={}&F_{N,d}(u)F_{L,f}(v)
 G(d+pu,f+pv)M_i(0)\\
 &+F_{N,f}(u)F_{L,d}(v)
 G(f+pu,d+pv)M_i(1).
\end{align*}
Use the same digit pair on both grids, then replace both upper
indices by their quotients on division by $p$. Equation~\eqref{strip}
shows inductively that we have summed over the choices already
processed, leaving the two binomial coefficients in the unprocessed
suffixes factored out. This uses addition even when $d=f$,
as the two indexed choices persist.

At the end, for final grids $G_1,G_2$ and final upper index
pairs $(N_1,L_1),(N_2,L_2)$, evaluate
\[
 \left(\binom{N_1}{b}^e G_1(b,0)
       -\binom{L_2}{b}^e G_2(0,b)\right)r
\]
for $0\le b<p$. These linear functionals give the desired weighted
values. Only the $p$ possible digits need be considered for each
endpoint.

At every stage keep the span of all reachable states, starting
with the $p$ initial states. Since the transitions are linear
and future digit pairs are independent of past ones, the new
span is the sum of the images of the old one. For a module of
rows over $R_j$ one can reduce generators to at most the number
of columns. In each nonzero column of the remaining rows choose
an entry of minimum valuation, normalise its unit factor and
clear that column in the other remaining rows. Every elimination
uses an actual multiple in $R_j$ and is reversible. No division
by a nonunit occurs. Thus the rows retained generate exactly
the required module. A final ideal of values is unchanged on
replacing the set of states by generators of its span, so its
valuation, taking $j$ for zero, is the desired minimum.
All grid factors can be obtained from short products: $R_{N,d}(0)$
uses $d$ terminal factors and $U(d)$, and each further step uses
$V$. In particular $N\bmod p^{j+1}$
determines $H\bmod p^j$ and every short product modulo $p^j$.
The terminal binomials at $b<p$ have unit denominator $b!$.
For fixed $p,j,h,e$ the cost of constructing the grids, reducing
the rows and making the updates is thus bounded independently
of the position. This proves the complexity assertion. For one character
use $M_i(0)=1$, $M_i(1)=(-1)^{\mathbf1_{i\in S}}$ and unit
endpoints. The missing factor $2^{-s}$ is a unit for odd $p$.
\end{proof}

For an arbitrary table of weights at odd $p$, apply
Proposition~\ref{separate} after computing the individual
character minima. There may be $2^s$ such minima. The linear
bound is per specified character or bounded-size presentation.
For unit total in the boundary problem take $j=J$ for an exact
answer in any length. Even without a cut-off, one can distinguish
an identically zero character sum from a nonzero one: its
unnormalised absolute value is at most
$2^{s+1+e\max(A_0+B_0,C_0+D_0)}$. Choose $p^j$ larger than this
bound and use integral divisibility. This last bound is for
termination only and can be exponential in the upper word length.
A short closed description of the higher-support minima remains
open.

\section{Complementary pairs for mixed upper digits}

Return to an odd prime. Keep $s\ge1$ and $1\le c<p$.
Let $u_0,\ldots,u_s$ be arbitrary digits and put
\[
 n=\sum_{i=0}^s u_i p^i,\quad V=\lfloor n/p\rfloor,
 \quad N=n+cp^{s+1},\quad r=v_p(n+1).
\]
Thus $0\le r\le s+1$, with $r=s+1$ precisely at the
boundary treated in Theorem~\ref{pair}. We take the four indices
in Section~\ref{all} to be
\[
              (A_0,B_0,C_0,D_0)=(N,V,n,V+cp^s).
\]
These are the full upper word, the interior word, the prefix
omitting the last digit and the suffix omitting the first.

\begin{main}[Mixed upper digits]\label{mixed}
For every $x$ one has
\[
 \beta_{\mathcal A}(\delta_x+\delta_{\bar x})
             \ \ge\  \min(J,r+2+2\nu).
\]
If $u_0>0$ and $r+1+\nu\ge s$, equality holds.
If $r+1+\nu<s$, equality holds whenever $u_0,u_1,u_s>0$.
\end{main}
\begin{proof}
We use the factor $F_{n,a}$ of \eqref{strip}. Write
$G_{n,a}(z)$ for its value at exponent one, so
$F_{n,a}(z)=G_{n,a}(z)^e$. For $p$-adic integers $X,Y$ with
$v_p(X-Y)=t\ge1$ one has
\[
                  v_p(X^e-Y^e)\ge t+\nu.
\]
For units this is equality when $t$ is finite, by the binomial
expansion of the quotient at one, first for $e/p^\nu$ and then
at every $p$th power. If both are nonunits, factoring the
difference gives at least $t+e-1\ge t+\nu$.

\smallskip\noindent\emph{Changing the last digit.}
For every $z\ge0$ and every end digit $b$,
\[
            F_{N,a}(z+p^sb)\equiv F_{n,a}(z)\pmod{p^J}.
\]
Indeed put $P=p^{s+1}$. For any integer $w$, the quotient
$U(w+P)/U(w)$ is the same unit modulo $P$, since the interval
contains a full set of unit residues after deletion of multiples
of $p$. Under the change of arguments the numerator index in
$R_{n,a}$ increases by $cP$, and the denominator indices
by $bP$ and $(c-b)P$. The corresponding factors cancel modulo
$P$, even for negative shifts. The borrow flag is unchanged.
When present, the factor $p(V-z)$ changes by $(c-b)P$.
This proves the congruence at exponent one, and powering gives
the required precision.

\smallskip\noindent\emph{Changing the lower suffix.}
We claim that for all $z,z'\ge0$
\begin{equation}\label{suffixmixed}
          G_{n,a}(z)\equiv G_{n,a}(z')\pmod{p^{r+1}}.
\end{equation}
For $r=0$ use Lemma~\ref{smooth} at exponent one and difference
order one. If $r\ge1$ then $u_0=p-1$, so there is no borrow and
\[
 G_{n,a}(z)=(-1)^a
     \prod_{\substack{1\le m\le a+pz\\p\nmid m}}
                       (1-(n+1)/m).
\]
The formula holds at $z=0$ by the binomial product. For the
step from $z$ to $z+1$, pair the denominator units $m$ in
$(a+pz,a+pz+p]$ with the numerator units $n+1-m$.
There are $p-1$ pairs. The signs cancel, including when some
numerator indices are negative. The reciprocal sum over this
block vanishes modulo $p$. Its product of displayed factors
is one modulo $p^{r+1}$ since $2r\ge r+1$.
This proves \eqref{suffixmixed}.

\smallskip\noindent\emph{Factorisation of the obstruction.}
Set
\[
   C_b(z)=\binom{V+cp^s}{z+p^sb}^{e},\qquad
   D_*(z)=\binom Vz^e .
\]
By \eqref{strip} and the last-digit congruence, for $k,k'$
associated to $x$,
\begin{align*}
 \mathcal A(x)+\mathcal A(\bar x)
 &\equiv \big(F_{n,a}(k)-F_{n,a}(k')\big)\\
 &\quad\cdot\big(C_b(k)D_*(k')-D_*(k)C_b(k')\big)
                                              \pmod {p^J}.
\end{align*}
By \eqref{suffixmixed} the first factor has valuation at least
$r+1+\nu$. At exponent one the second factor vanishes modulo
$p$, since $(1+X)^{V+cp^s}\equiv(1+X)^V(1+X^{p^s})^c$
and $V<p^s$. Powering the two products raises this bound to
$1+\nu$. This proves the assertion for arbitrary digits.

\smallskip\noindent\emph{Sharpness.}
When $u_0>0$, the choice $a=1$, $b=k=k'=0$ gives
$2(N^e-n^e)$ of valuation $J$. Suppose now $r+1+\nu<s$
and $u_0,u_1,u_s>0$. In particular $s\ge2$. Choose $b=k'=0$
and $k=p^{s-1}+1$, orienting each input pair to produce these
two integers at the prescribed $x$. Then $\binom Vk$ is a unit
by taking the coefficient of $X^k$ in
$\prod_{i=1}^s(1+X^{p^{i-1}})^{u_i}$ modulo $p$.
Moreover
\[
 \binom{V+cp^s}{k}\bigg/\binom Vk
    =\prod_{m=0}^{p^{s-1}}\left(1+\frac{cp^s}{V-m}\right)
                 \equiv 1+\frac{cp}{u_s}\pmod{p^2}.
\]
In fact $V\bmod p^{s-1}$ lies strictly between zero and
$p^{s-1}$ since $u_1>0$. At this unique index $m$ the
denominator is $u_s p^{s-1}$, and the others have smaller
valuation. The second factor of the obstruction therefore
has valuation exactly $1+\nu$.

Both $G_{n,0}(z)$ and $G_{n,1}(z)$ are units since $u_0>0$.
Taking their quotient in the definition gives
\[
 \frac{G_{n,1}(k)}{G_{n,0}(k)}-
 \frac{G_{n,1}(0)}{G_{n,0}(0)}
     =\frac{n-pk}{1+pk}-n
     =-\frac{pk(n+1)}{1+pk}.
\]
Its valuation is $r+1$, since $p\nmid k$. By
\eqref{suffixmixed}, at least one of $a=0,1$ gives
$v_p(G_{n,a}(k)-G_{n,a}(0))=r+1$. After powering, the first
factor thus has exact valuation $r+1+\nu$. Their product has
valuation $r+2+2\nu<J$, proving sharpness.
\end{proof}

For instance, at a repeated interior upper digit, $r=0$.
The complementary precision is $\min(J,2+2\nu)$, so even away
from maximal digits a complementary pair suffices for full
precision exactly when $\nu\ge s-1$. For two words with the same
positive final digit and different runs of maximal initial
digits this threshold can differ by as much as $s-1$.

\begin{example}[A zero at the first position]
Take $p=e=3$, $s=c=1$ and $n=0$. Then $J=3$ but the
complementary precision is six. Indeed for $a>0$ the second
product is zero and the first can be nonzero only if $k'=b=0$.
Then $1\le a+3k<9$ is prime to three, so
$\binom{9}{a+3k}$ has valuation two. With $k=k'=0$ and
$a=1,b=0$ the sum is $2\cdot9^3$.
For $a=0$, the inputs with $b>0$ give zero, since $b=1$
requires $k=k'=0$ in either nonzero product and these cancel.
For $a=b=0$ only a pair with one lower word zero can contribute.
Writing $t$ for the other word, a nonzero result requires
$t=1$ or $2$ and is
$\binom{9}{3t}^3-\binom3t^3=84^3-3^3$,
a multiple of $3^6$. Thus the nonvanishing assumption in
the first equality assertion of Theorem~\ref{mixed} cannot be
dropped in general.
\end{example}

\section{Example and scope}
At $p=3$, $s=4$, $e=9$, $c=2$, we have $J=7$ and $B=3$.
Writing bits in increasing order of significance, the choices
$0000$ and $0111$ attain precision six. Replacing $0111$ by
$1111$ gives seven. The statement for every pair uses the
special form of the upper indices. For mixed words Theorem~\ref{mixed} treats complementary pairs.
The general classification of other pairs remains open. For unrestricted supports the first extra
test is sharp. Theorem~\ref{transfer} computes the higher minima, while
the explicit tests of Theorem~\ref{six} apply in their stated range.

\section{Code and reproducibility}
The program \texttt{check.py} enumerates short words by ordinary
binomial coefficients, records the exact minima, and checks
all unit ratios in the two-point criterion at the specified
precisions. The program \texttt{extra.py} independently evaluates
the original binomial differences by factorials with their
$p$-parts removed, checking \eqref{triplecoef}, \eqref{skip}, \eqref{exceptional} and the remaining
higher supports on $2\,808$ cubes of lengths five and six for
$p=3,5,7$. It also verifies Example~\ref{counter} by ordinary
binomial coefficients. These finite tests play no role in the
proofs.
The program \texttt{transfer.py} uses NumPy, with integer
overflow guards for the chosen tests. It compares all characters
in ten short instances including two at the prime two to direct binomials and gives longer
examples including mixed support of size five and seven.

The paper and its reproducibility supplement are archived together
at Zenodo \cite{archive}, DOI \href{https://doi.org/10.5281/zenodo.25908709}{10.5281/zenodo.25908709}. The supplement
includes the programs, reference outputs and instructions for
running the checks in a clean working directory.
The script \texttt{mixed.py} checks Theorem~\ref{mixed}
using integer binomial coefficients on $4\,664\,824$ exhaustively
enumerated tuples and $3\,520$ sampled tuples. It also verifies
$1\,226$ equality witnesses.

\section*{Provenance statement}
OpenAI ChatGPT and Codex assisted with the mathematical arguments, writing and computational checks. The arguments are presented for independent review. No formal verification is claimed.

\end{document}